\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ann}{\operatorname{Ann}}

\newcommand{\mub}{\bar\mu}

\begin{document}

\hypersetup{pdftitle={Cardy's crossing probability at abelian cross-ratios and in regular polygons},pdfauthor={Shawn Krisman}}
\title[Cardy's formula at abelian cross-ratios]{Cardy's crossing probability at abelian cross-ratios\\and in regular polygons}

\author{Shawn Krisman}


\begin{abstract}
Let $\alpha(\eta)=I_\eta(\frac13,\frac13)$ be Cardy's crossing probability for critical planar percolation, as a
function of the cross-ratio $\eta\in(0,1)$ of the four marked boundary points, and put $\theta=\eta(1-\eta)$. We
prove that if $\theta$ lies in an abelian extension of $\QQ$, then $\alpha(\eta)$ is transcendental unless $\theta$
is one of four explicit algebraic numbers, where $\alpha(\eta)$ is $\frac12$, $\frac15$ or $\frac45$, $\frac27$ or
$\frac57$, and $\frac13$ or $\frac23$. If $\eta$ itself lies in an abelian extension of $\QQ$, only the values
$\frac12,\frac13,\frac23$ remain. All exceptional values occur. Consequently, for any four vertices of a regular
polygon, the crossing probability between two opposite boundary arcs they cut out is $\frac12$, $\frac13$, $\frac23$ or a
transcendental number. The value $\frac13$ does occur: in the regular $18$-gon with vertices $v_0,\dots,v_{17}$, the
crossing probability between the arcs $v_0v_1$ and $v_3v_5$ is exactly $\frac13$. The crossing probabilities between
opposite sides of the regular hexagon and of the regular octagon are transcendental. In Carleson's equilateral triangle,
where the crossing probability is the position of a point on a side, the result singles out the seven rational
positions with abelian $\theta$. The proof combines Schneider's theorem for the elliptic logarithm on $y^2=x^3+16$
with the Galois action on its torsion points: an abelian hypothesis forces $\bar a/a$ to be a root of unity modulo
the annihilator ideal of the point, for every unit $a$, and this leaves a finite computation. Conditionally on a
recent unverified formal statement about periods of curves (which would also give irrationality exponent $2$ for
$\pi$), every transcendental value above has irrationality exponent $2$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Cardy's formula}
Let $\Omega$ be a Jordan domain with four boundary points $z_1,z_2,z_3,z_4$ in counterclockwise order, and let
$\phi$ map $\Omega$ conformally onto the unit disc. For critical site percolation on the triangular lattice,
Smirnov \cite{Smi01} proved that the probability of an open crossing from the boundary arc $z_1z_2$ to the arc
$z_3z_4$ converges, in the scaling limit, to a conformal invariant (\cite[Cor.~2]{Smi09}), given by Cardy's formula
\cite{Car92}; we use it in the form of \cite[eq.~(3)]{KZ03}:
\begin{equation}\label{eq:cardy}
\begin{gathered}
  \alpha(\eta)=\frac{3\Gamma(2/3)}{\Gamma(1/3)^2}\,\eta^{1/3}\,{}_2F_1\!\left(\tfrac13,\tfrac23;\tfrac43;\eta\right)
  \\=\frac{1}{B(\frac13,\frac13)}\int_0^\eta s^{-2/3}(1-s)^{-2/3}\,ds=I_\eta\!\left(\tfrac13,\tfrac13\right),
\end{gathered}
\end{equation}
where
\begin{equation}\label{eq:cr}
  \eta=\frac{(w_1-w_2)(w_3-w_4)}{(w_1-w_3)(w_2-w_4)}\in(0,1),\qquad w_k=\phi(z_k).
\end{equation}
The cross-ratio is invariant under M\"obius maps, so any conformal map to the disc or the half-plane gives the same
$\eta$. A small arc $z_1z_2$ gives $\eta\to0$ and $\alpha\to0$, and $\alpha(1-\eta)=1-\alpha(\eta)$. For a rectangle
of aspect ratio $r$, $\eta=\lambda(ir)$ is the modular lambda function, and we use the conventions of
\cite{KZ03}, as in our earlier paper \cite{Kri26}.

In \cite{Kri26} we proved that the crossing probability $\pi_h(r)=\alpha(\lambda(ir))$ of a rectangle is
transcendental whenever $r^2\in\QQ$ and $r\ne1$. There the cross-ratio is a singular modulus, a value of a modular
function at a CM point. In this paper we take the cross-ratio, or $\theta=\eta(1-\eta)$, to lie in an abelian
extension of $\QQ$. This covers rational cross-ratios, cross-ratios in cyclotomic fields, and in particular every
configuration of four vertices of a regular polygon. It also covers Carleson's equilateral triangle, where the
answer is not ``always transcendental''.

\subsection{Results}
Put
\[
  \theta=\eta(1-\eta)\in(0,\tfrac14].
\]
Since $\alpha(1-\eta)=1-\alpha(\eta)$, the number $\theta$ determines $\alpha(\eta)$ up to $\alpha\mapsto1-\alpha$.
Let
$\theta_5=0.0412898214\ldots$, $\theta_7=0.1061286002\ldots$ and $\theta_9=0.1506442514\ldots$ be the unique roots
in $(0,\frac14]$ of the irreducible polynomials
\begin{gather*}
  5T^4-95T^3-15T^2+25T-1,\\
  T^6-141T^5-363T^4+1924T^3-741T^2+48T+1,\\
  T^3+24T^2+3T-1,
\end{gather*}
respectively. The fields $\QQ(\theta_5)$, $\QQ(\theta_7)$ and $\QQ(\theta_9)$ are cyclic of degrees $4,6,3$ and
discriminants $3^2 5^3$, $3^3 7^5$ and $3^4$ (PARI's \texttt{nfdisc} and \texttt{galoisinit}; script
\texttt{tors\_eta.gp}).

\begin{theorem}\label{thm:P}
Let $\eta\in(0,1)$, and suppose that $\theta=\eta(1-\eta)$ lies in an abelian extension of $\QQ$. Then $\alpha(\eta)$
is algebraic if and only if $\theta\in\{\frac14,\theta_5,\theta_7,\theta_9\}$. In that case
\[
  \alpha(\eta)=\tfrac12,\qquad \alpha(\eta)\in\{\tfrac15,\tfrac45\},\qquad \alpha(\eta)\in\{\tfrac27,\tfrac57\},
  \qquad \alpha(\eta)\in\{\tfrac13,\tfrac23\},
\]
respectively. Otherwise $\alpha(\eta)$ is transcendental.
\end{theorem}

\begin{theorem}\label{thm:Pprime}
Let $\eta\in(0,1)$ lie in an abelian extension of $\QQ$. Then $\alpha(\eta)$ is algebraic if and only if
$\theta\in\{\frac14,\theta_9\}$, that is, $\eta\in\{\frac12,\eta_9,1-\eta_9\}$, where $\eta_9=0.1847925309\ldots$ is a
root of $x^3+3x^2-6x+1$ (a cyclic cubic field, the maximal real subfield of $\QQ(\zeta_9)$). Then
$\alpha(\eta)\in\{\frac12,\frac13,\frac23\}$; otherwise $\alpha(\eta)$ is transcendental.
\end{theorem}

The three nonzero exceptional values $\theta_5,\theta_7,\theta_9$ come from torsion points of order $5$, $7$ and $9$
on the curve $y^2=x^3+16$; Theorem~\ref{thm:P} is sharp, since all four values of $\theta$ are abelian. The
corresponding $\eta_5,\eta_7$ have degree $8$ and $12$ and are not abelian, which is what separates the two theorems.

\begin{corollary}[Regular polygons]\label{cor:polygon}
Let $v_0,\dots,v_{n-1}$ be the vertices of a regular $n$-gon in counterclockwise order, and let $0\le a<b<c<d\le n-1$.
The scaling limit of the crossing probability for critical site percolation on the triangular lattice between the boundary arcs $v_av_b$ and $v_cv_d$ is
$\frac12$, $\frac13$, $\frac23$, or a transcendental number. In particular:
\begin{enumerate}
\item the crossing probability between opposite sides of the regular hexagon ($\eta=\frac14$, $\theta=\frac3{16}$) and
  of the regular octagon ($\theta=\frac18$) is transcendental;
\item in the regular $18$-gon, the crossing probability between the arcs $v_0v_1$ and $v_3v_5$ is exactly $\frac13$
  (here $\theta=\theta_9$).
\end{enumerate}
\end{corollary}

So in a regular polygon an algebraic crossing probability other than $\frac12$ forces $\theta=\theta_9$, and then
$\QQ(\zeta_9)^+=\QQ(\eta_9)\subseteq\QQ(\zeta_n)$, so $9\mid n$. Numerically, for $n\le210$ the value $\theta_9$
occurs exactly when $18\mid n$ (Remark~\ref{rem:scan}). The value $\frac12$ occurs in symmetric configurations, but
not only there: in the regular $12$-gon the arcs $v_0v_1$ and $v_3v_{10}$ give $\eta=\frac12$.

In an equilateral triangle Cardy's formula becomes linear: this is ``Cardy's formula in Carleson's form''
\cite[Cor.~3]{Smi09}. Explicitly, the Schwarz--Christoffel
map $F(s)=\int_0^s t^{-2/3}(1-t)^{-2/3}dt$ sends the upper half-plane onto an equilateral triangle with vertices
$A=F(0)$, $B=F(1)$, $C=F(\infty)$, and sends $s=\eta\in(0,1)$ to the point $X$ of the side $AB$ with
$|AX|/|AB|=I_\eta(\frac13,\frac13)$. The marked points $0,\eta,1,\infty$ have cross-ratio \eqref{eq:cr} equal to
$\eta$, so the crossing probability between the segment $AX$ and the side $BC$ is $\alpha(\eta)=|AX|/|AB|$. So every
rational $\alpha\in(0,1)$ is attained at an algebraic cross-ratio (see the proof of Corollary~\ref{cor:carleson}),
and any transcendence
statement must exclude these points. Theorems~\ref{thm:P} and~\ref{thm:Pprime} say exactly which of them are
abelian.

\begin{corollary}[Carleson's triangle]\label{cor:carleson}
For rational $\alpha\in(0,1)$, let $\eta_\alpha\in(0,1)$ be the cross-ratio with $\alpha(\eta_\alpha)=\alpha$, and
$\theta_\alpha=\eta_\alpha(1-\eta_\alpha)$. Then $\theta_\alpha$ lies in an abelian extension of $\QQ$ if and only if
$\alpha\in\{\frac12,\frac15,\frac45,\frac27,\frac57,\frac13,\frac23\}$, and $\eta_\alpha$ does if and only if
$\alpha\in\{\frac12,\frac13,\frac23\}$.
\end{corollary}

For example, $\theta_{1/4}$ has degree $4$ with Galois group $D_4$ (it is row~2 of \cite[Table~1]{Kri26}).

\begin{remark}[Irrationality exponents, conditional]\label{rem:mu}
For every algebraic $\eta\in(0,1)$ the number $\alpha(\eta)$ lies in the field generated over $\Qbar$ by iterated
integrals on smooth affine curves over $\Qbar$ along piecewise $C^1$ paths with algebraic endpoints, the field
\texttt{curvePeriodField} of \cite{OAI382} (Section~\ref{sec:mu}). The Lean file \cite{OAI382} states, in the
Comparator challenge format, that every irrational real element of this field has irrationality exponent~$2$; the
same repository contains a Lean proof of the statement (file
\texttt{OAI/NumberTheory/}\allowbreak\texttt{Transcendence/}\allowbreak\texttt{CurvePeriods/}\allowbreak
\texttt{ApproximationAndSubspace.lean}). We have not checked that proof,
and it has not been refereed. The statement is strong: it would also give irrationality exponent $2$ for
$\pi=\int_0^14\,dx/(1+x^2)$ and for $\log2=\int_1^2dx/x$, both well-known open problems. \emph{If} the statement
holds, then every transcendental value in Theorems~\ref{thm:P} and~\ref{thm:Pprime}, Corollary~\ref{cor:polygon}
and \cite[Thm.~1.1]{Kri26} has irrationality exponent exactly $2$. Nothing else in this paper depends on it.
\end{remark}

\subsection{Method}
Write $E:y^2=x^3+16$. As in \cite{Kri26}, $\alpha(\eta)$ is the ratio of two elliptic logarithms on $E$, which has
complex multiplication by $\cO=\ZZ[\omega]$, $\omega=e^{2\pi i/3}$. By a theorem of Schneider, $\alpha(\eta)$ is
rational or transcendental for algebraic $\eta$, and rational exactly when an explicit real point $P(\eta)$ is torsion
(Theorem~\ref{thm:A}). Here $\theta=-x(P)^3/64$ and $\eta=(y(P)+4)/8$. Suppose $P$ is torsion with annihilator
$\fn\subset\cO$. The Galois group of $\Qbar$ over $K=\QQ(\sqrt{-3})$ acts on $P$ through a character
$\rho:\Gal(\Qbar/K)\to(\cO/\fn)^\times$. Since $P$ is real, complex conjugation $c$ conjugates $\rho$:
$\rho(c\sigma c^{-1})=\overline{\rho(\sigma)}$. If $\theta$ (or $\eta$) lies in an abelian extension, the commutators
$[c,\sigma]$ fix it, and so $\bar a/a$ lies in the image of $\mu_6$ (or $\mu_3$) in $(\cO/\fn)^\times$ for every $a$.
The main theorem of complex multiplication supplies enough elements $a$ (Proposition~\ref{prop:degree}). The
resulting condition allows only finitely many ideals $\fn$ (Proposition~\ref{prop:survivors}), and a finite
computation with division polynomials finishes the proof.

Compared with \cite{Kri26}, the argument is shorter and needs no ring class fields: the hypothesis acts directly on
$\theta$, and only the ray class field side of \cite{Kri26} is used. As in \cite[Prop.~4.3]{Kri26}, the
identification of $K(\theta)$ with a ray class field holds for every $\fn$, including $\fn\mid2$ and
$\fn\mid\sqrt{-3}$ (Proposition~\ref{prop:degree}).

\subsection{Conventions}
Results that rest on computer calculations name the script that certifies them (Appendix~\ref{sec:computation}).
We write $\mub_m$ for the image of the group $\mu_m$ of $m$-th roots of unity in $(\cO/\fn)^\times$; the map
$\mu_6\to(\cO/\fn)^\times$ is injective unless $\fn\mid2$ or $\fn\mid\sqrt{-3}$, and nothing below needs injectivity.
We put $\lambda=\sqrt{-3}=1+2\omega$, so $\lambda\cO$ is the prime above $3$ and $\bar\lambda=-\lambda$. Bars denote
complex conjugation on $\cO$, on $\CC$, and on $E(\CC)$.

\section{The elliptic curve and Schneider's dichotomy}\label{sec:curve}

We recall the setting of \cite[\S\S2--3]{Kri26}. The substitution $x=-4w$, $y=8s-4$, $w^3=s(1-s)$ turns the integrand
of \eqref{eq:cardy} into a multiple of the invariant differential of
\[
  E:\ y^2=x^3+16,
\]
isomorphic over $\QQ$ to $y^2+y=x^3$ (conductor $27$, in Cremona's isogeny class $27a$; put $x=4X$, $y=4(2Y+1)$), with $j=0$, $\mathrm{End}(E)=\cO=\ZZ[\omega]$ acting by $[\omega](x,y)=(\omega x,y)$, and CM
field $K=\QQ(\sqrt{-3})$. For $\eta\in(0,1)$ put
\[
  P(\eta)=\bigl(-4\theta^{1/3},\ 8\eta-4\bigr)\in E(\RR),\qquad \theta=\eta(1-\eta),
\]
with the real cube root. Then
\begin{equation}\label{eq:thetaeta}
  \theta=-\frac{x(P)^3}{64},\qquad \eta=\frac{y(P)+4}{8}.
\end{equation}
Let $Q_0=(0,-4)$, a point of order $3$, and let $L(\eta)$ be the integral of $dx/(2y)$ along the image of the real path
$s\in[0,\eta]$, which runs on $E(\RR)$ from $Q_0$ to $P(\eta)$. Then $\alpha(\eta)=L(\eta)/L(1)$
\cite[Prop.~2.1]{Kri26}.

\begin{theorem}[{\cite[Thm.~1.2]{Kri26}}, from Schneider \cite{Sch37}]\label{thm:A}
If $\eta\in(0,1)$ is algebraic, then $\alpha(\eta)$ is either rational or transcendental. It is rational if and only if
$P(\eta)$ is a torsion point.
\end{theorem}

\begin{lemma}\label{lem:denominator}
If $P(\eta)$ is a torsion point of order $n$, then $n\,\alpha(\eta)\in\ZZ$.
\end{lemma}

\begin{proof}
Let $\Lambda$ be the period lattice of $dx/(2y)$ and $\Omega_\RR>0$ a generator of $\Lambda\cap\RR$. The curve
$E(\RR)$ is connected (the cubic $x^3+16$ has one real root), so the elliptic logarithm $u$ identifies it with
$\RR/\ZZ\Omega_\RR$, with $u(0)=0$; the points $\pm Q_0$ of order $3$ sit at $u\equiv\pm\Omega_\RR/3$. The path
$s\mapsto P(s)$, $s\in[0,1]$, is an injective arc of $E(\RR)$ from $Q_0$ to $-Q_0$ that avoids the origin, and the
integral $L(\eta)$ of the positive integrand increases with $\eta$, so $u$ increases along it. Starting from
$u(Q_0)\equiv2\Omega_\RR/3$ it would pass $u\equiv0$ before reaching $-Q_0$; hence $u(Q_0)\equiv\Omega_\RR/3$, the arc is
$\Omega_\RR/3\le u\le2\Omega_\RR/3$, $L(\eta)=u(P(\eta))-\Omega_\RR/3$ with $u(P(\eta))$ taken in this interval, and
$L(1)=\Omega_\RR/3$. So $\alpha(\eta)=3u(P(\eta))/\Omega_\RR-1$. Since $nP(\eta)=0$, $u(P(\eta))\in\frac1n\ZZ\Omega_\RR$,
and $\alpha(\eta)\in\frac3n\ZZ-1\subseteq\frac1n\ZZ$.
\end{proof}

\section{The Galois character of a real torsion point}\label{sec:character}

Throughout this section $P\ne0$ is a torsion point of $E$ with annihilator
$\fn=\Ann_\cO(P)=\{a\in\cO:[a]P=0\}\ne\cO$. Put $G_K=\Gal(\Qbar/K)$.

\begin{lemma}\label{lem:character}
\begin{enumerate}
\item $E[\fn]=\cO\cdot P$, and $E[\fn]\cong\cO/\fn$ as $\cO$-modules.
\item There is a homomorphism $\rho:G_K\to(\cO/\fn)^\times$ with $\sigma(P)=[\rho(\sigma)]P$ for all $\sigma\in G_K$.
  Let $I=\rho(G_K)$.
\item Let $c\in\Gal(\Qbar/\QQ)$ be the restriction of complex conjugation, for the embedding $\Qbar\subset\CC$ in
  which $E(\RR)\subset E(\CC)$ is defined. If $P\in E(\RR)$, then $\bar\fn=\fn$, and for every $\sigma\in G_K$ we have
  $c\sigma c^{-1}\in G_K$ and $\rho(c\sigma c^{-1})=\overline{\rho(\sigma)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $h_K=1$, the period lattice of $E$ is $\Omega_0\cO$ for some $\Omega_0\in\CC^\times$, so
$E[\fn]\cong\fn^{-1}\cO/\cO\cong\cO/\fn$. The submodule $\cO P\cong\cO/\fn$ has the same order, so it is all of
$E[\fn]$.
(2) The endomorphisms of $E$ are defined over $K$, so each $\sigma\in G_K$ commutes with them. Hence $\sigma P$ has
annihilator $\fn$, so it generates $E[\fn]$ and $\sigma P=[a]P$ for some $a$ with $a\bmod\fn$ a unit, unique modulo
$\fn$. Then $\sigma\tau P=\sigma[a_\tau]P=[a_\tau]\sigma P=[a_\tau a_\sigma]P$, so $\rho$ is a homomorphism.
(3) $E$ is defined over $\QQ$, and $c\circ[a]=[\bar a]\circ c$ on $E(\CC)$ (true for $a=\omega$, since
$[\omega](x,y)=(\omega x,y)$). If $cP=P$, then $[a]P=0$ iff $[\bar a]P=c[a]P=0$, so $\bar\fn=\fn$. The subgroup
$G_K$ is normal in $\Gal(\Qbar/\QQ)$. Finally
$c\sigma c^{-1}P=c\sigma P=c[\rho(\sigma)]P=[\overline{\rho(\sigma)}]cP=[\overline{\rho(\sigma)}]P$.
\end{proof}

\begin{lemma}\label{lem:stab}
For $\sigma\in G_K$: $\sigma$ fixes $x(P)^3$ if and only if $\rho(\sigma)\in\mub_6$, and $\sigma$ fixes $y(P)$ if and
only if $\rho(\sigma)\in\mub_3$.
\end{lemma}

\begin{proof}
For $Q\in E$, $Q\neq0$: $x(Q)^3=x(P)^3$ gives $y(Q)^2=y(P)^2$, so $Q=\pm[\omega^k]P$, that is $Q\in\mu_6P$; and
$y(Q)=y(P)$ gives $x(Q)=\omega^kx(P)$, so $Q\in\mu_3P$. Conversely these points have the same $x^3$, respectively $y$.
Apply this to $Q=\sigma P=[\rho(\sigma)]P$; and $[\rho(\sigma)]P=[\zeta]P$ for some $\zeta\in\mu_m$ means exactly
$\rho(\sigma)\equiv\zeta\pmod\fn$.
\end{proof}

\begin{proposition}\label{prop:degree}
$K(x(P)^3)$ is the ray class field $K_\fn$ of $K$ modulo $\fn$, and $[K(x(P)^3):K]=|(\cO/\fn)^\times/\mub_6|$.
Hence $I\cdot\mub_6=(\cO/\fn)^\times$. If $P=P(\eta)$, then $K(x(P)^3)=K(\theta)$ by \eqref{eq:thetaeta}.
\end{proposition}

\begin{proof}
For $j=0$ the Weber function is $h(Q)=c_E\,x(Q)^3$ with a constant $c_E\in\QQ^\times$ \cite[Ch.~II, \S5]{Sil94}, so $K(x(P)^3)=K(h(P))$. If $\sigma\in G_K$ fixes $h(P)$, then $\rho(\sigma)\equiv\zeta$ for
some $\zeta\in\mu_6$ (Lemma~\ref{lem:stab}), so $\sigma Q=[\zeta]Q$ for every $Q\in E[\fn]=\cO P$, and $\sigma$
fixes $h(Q)$. Hence $K(h(P))=K(h(E[\fn]))$, which is $K_\fn$ by the main theorem of complex multiplication
\cite[Ch.~II, Thm.~5.6]{Sil94} (with $j(E)=0$); that theorem holds for every integral ideal. Since $h_K=1$, the exact
sequence $\cO^\times\to(\cO/\fn)^\times\to\mathrm{Cl}_\fn(K)\to\mathrm{Cl}(K)=1$ \cite[Ch.~VI, \S1]{Neu99} gives
$[K_\fn:K]=|(\cO/\fn)^\times/\mub_6|$. On the other hand, by Lemma~\ref{lem:stab},
\[
  [K(x(P)^3):K]=[G_K:\rho^{-1}(\mub_6)]=|I/(I\cap\mub_6)|=|I\mub_6/\mub_6|.
\]
So the subgroup $I\mub_6/\mub_6$ is all of $(\cO/\fn)^\times/\mub_6$.
\end{proof}

\begin{remark}
The identification is \cite[Prop.~4.3]{Kri26}; we repeat the proof because we need the consequence
$I\mub_6=(\cO/\fn)^\times$. Non-injectivity of $\mu_6\to(\cO/\fn)^\times$, which happens only for
$\fn\in\{\cO,2,\lambda\}$, changes $|\mub_6|$ on both sides of the count. For example $\fn=2\cO$ gives $K_\fn=K$,
matching $\theta=\frac14$.
\end{remark}

\section{The conjugation condition}\label{sec:conj}

\begin{proposition}\label{prop:conj}
Let $P$ be a real torsion point with annihilator $\fn$, and let $m\in\{3,6\}$. Suppose that $x(P)^3$ (if $m=6$), or
$y(P)$ (if $m=3$), lies in an abelian extension of $\QQ$. Then
\[
  (\mathrm{CONJ}_m)\qquad \bar a/a\in\mub_m\quad\text{for every }a\in(\cO/\fn)^\times .
\]
\end{proposition}

\begin{proof}
Let $L/\QQ$ be abelian and contain the number $t=x(P)^3$ (resp.\ $t=y(P)$). Every commutator in
$\Gal(\Qbar/\QQ)$ acts trivially on $L$, hence fixes $t$. For $\sigma\in G_K$ and the complex conjugation $c$ of
Lemma~\ref{lem:character}(3), the
commutator $c\sigma c^{-1}\sigma^{-1}$ lies in $G_K$, and by Lemma~\ref{lem:character}(3)
\[
  \rho(c\sigma c^{-1}\sigma^{-1})=\overline{\rho(\sigma)}/\rho(\sigma).
\]
By Lemma~\ref{lem:stab}, $\bar b/b\in\mub_m$ for every $b\in I$. A general $a\in(\cO/\fn)^\times$ is $a=b\zeta$ with
$b\in I$, $\zeta\in\mub_6$ (Proposition~\ref{prop:degree}), and $\bar\zeta/\zeta=\zeta^{-2}\in\mub_3\subseteq\mub_m$.
So $\bar a/a=(\bar b/b)\zeta^{-2}\in\mub_m$.
\end{proof}

\begin{remark}
For $\fn=\bar\fn$, condition $(\mathrm{CONJ}_6)$ is equivalent to $\Gal(K_\fn/\QQ)$ being abelian: complex
conjugation acts on $\Gal(K_\fn/K)\cong(\cO/\fn)^\times/\mub_6$ by $a\mapsto\bar a$, by the equivariance of the Artin
map. We do not need this, but it gives an independent check of Proposition~\ref{prop:survivors} with
ray class groups (script \texttt{ray\_abelian.gp}).
\end{remark}

\section{The ideals allowed by the conjugation condition}\label{sec:enum}

Both conditions pass to the components of $\fn$. Since $\fn=\bar\fn$, we can write $\fn=\prod\fq$ with each $\fq$ a
conjugation-stable prime-power component: $\fq=p^e$ for an inert prime $p$, $\fq=\lambda^e\cO$, or $\fq=\fp^e\bar\fp^e$
for a split prime $p=\fp\bar\fp$. By the Chinese remainder theorem, $(\cO/\fn)^\times=\prod(\cO/\fq)^\times$
compatibly with conjugation, and $(\mathrm{CONJ}_m)$ for $\fn$ implies $(\mathrm{CONJ}_m)$ for each $\fq$, with
$\mub_m$ replaced by the image $\mub_m(\fq)$ of $\mu_m$ in $(\cO/\fq)^\times$.

\begin{lemma}\label{lem:bounds}
Let $\fq$ be a conjugation-stable prime-power component satisfying $(\mathrm{CONJ}_m)$.
\begin{enumerate}
\item If $p=\fp\bar\fp$ splits, then $m=6$ and $\fq=7\cO$.
\item If $p$ is inert, then $\fq\in\{2\cO,4\cO,5\cO\}$ for $m=6$, and $\fq=2\cO$ for $m=3$.
\item If $\fq=\lambda^e\cO$, then $e\le3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\fq=\fp^e\bar\fp^e$, $u\in\ZZ$ prime to $p$, and choose $a\in\cO$ with $a\equiv u\bmod\fp^e$ and
$a\equiv1\bmod\bar\fp^e$. Then $\bar a\equiv1\bmod\fp^e$, so $\bar a/a\equiv u^{-1}\bmod\fp$. Hence every element of
$(\cO/\fp)^\times=\FF_p^\times$ lies in the image of $\mu_m$, so $p-1\le m$. The split primes are $p\equiv1\bmod3$, so
$p=7$ and $m=6$. If $e\ge2$, take $u=8$: then $\bar a/a\equiv8^{-1}\bmod\fp^2$ is $\equiv1\bmod\fp$ but not
$\bmod\fp^2$, while $\mu_6$ injects into $(\cO/\fp)^\times$, so no root of unity is $\equiv8^{-1}\bmod\fp^2$.

(2) On $\cO/p=\FF_{p^2}$ conjugation is the Frobenius, so $a\mapsto\bar a/a=a^{p-1}$ maps onto the subgroup of order
$p+1$. It must lie in the image of $\mu_m$, which has order dividing $m$; so $p+1\mid6$ ($m=6$) or $p+1\mid3$
($m=3$). The inert primes are $p\equiv2\bmod3$, so $p\in\{2,5\}$, respectively $p=2$. Exponents: for $5^2$, the unit
$a=1+5\omega$ gives $\bar a/a\equiv1+5(\bar\omega-\omega)=1-5\lambda\bmod25$, which is $\equiv1\bmod5$ but not
$\bmod25$, while $\mu_6$ injects into $(\cO/5)^\times$. For $2^3$, $a=1+4\omega$ gives
$\bar a/a\equiv1-4\lambda\not\equiv1\bmod8$ (as $\lambda\notin2\cO$), while a root of unity $\equiv1\bmod4$ is $1$
(it is $\pm1$ since it is $\equiv1\bmod2$, and $-1\not\equiv1\bmod4$). For $m=3$ and $4\cO$: $a=1+2\omega=\lambda$
has $\bar a/a=-1$, and $-1\notin\{1,\omega,\omega^2\}\bmod4$.

(3) For $e\ge4$, $a=1+3\omega$ gives $\bar a/a\equiv1+3(\bar\omega-\omega)=1-3\lambda\bmod\lambda^4$, which is
$\equiv1\bmod\lambda^3$ but not $\bmod\lambda^4$ ($3\lambda$ has valuation $3$). A root of unity $\zeta\equiv1\bmod
\lambda^2$ is $1$: $-1\not\equiv1\bmod\lambda$, and $\omega^{\pm1}-1$ and $-\omega^{\pm1}-1$ have valuation $1$ and
$0$.
\end{proof}

\begin{proposition}\label{prop:survivors}
The conjugation-stable ideals satisfying $(\mathrm{CONJ}_6)$ are exactly
\[
  \cO,\ \lambda,\ \lambda^2,\ \lambda^3,\ 2,\ 2\lambda,\ 4,\ 5,\ 7 ,
\]
and those satisfying $(\mathrm{CONJ}_3)$ are exactly $\cO,\lambda,\lambda^2,\lambda^3,2,2\lambda$. Consequently, under
the hypothesis of Proposition~\ref{prop:conj}, $P\in E[4]\cup E[5]\cup E[6]\cup E[7]\cup E[9]$ if $m=6$, and
$P\in E[6]\cup E[9]$ if $m=3$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:bounds}, $\fn$ divides $4\lambda^3\cdot5\cdot7$ ($m=6$) or $2\lambda^3$ ($m=3$). The $48$,
respectively $8$, divisors of the form $2^a\lambda^b5^c7^d$ were tested exactly: $(\mathrm{CONJ}_m)$ holds for
$\fn$ if and only if, for each component $\fq_i$, every value $\bar a/a$ ($a\in(\cO/\fq_i)^\times$) is the image of a
root of unity $\zeta\in\mu_m$ with $\zeta\equiv1$ modulo all other components. (This is equivalent to
$(\mathrm{CONJ}_m)$: $a\mapsto\bar a/a$ is a homomorphism of $(\cO/\fn)^\times$, this group is generated by the
units that are $1$ at all but one component, and $\mub_m$ is a subgroup.) Script \texttt{conj\_enum2.py}; the
same script compares this component test with a brute-force test over all of $(\cO/\fn)^\times$ for the $134$ ideals
of norm $\le3\cdot10^4$ in a larger box, with no disagreement. For $m=6$ the list agrees with an independent PARI
computation of the conjugation action on the ray class groups $\mathrm{Cl}_\fn(K)$, over all conjugation-stable
$\fn=2^a\lambda^b5^c7^d11^e13^f$ with $a\le4$, $b\le6$, $c,d\le2$, $e,f\le1$ (script \texttt{ray\_abelian.gp}).
Finally, $\lambda^3\mid9$, $2\lambda\mid6$, and the other survivors divide $4$, $5$ or $7$.
\end{proof}

\section{The finite check and the proofs of Theorems~\ref{thm:P} and~\ref{thm:Pprime}}\label{sec:finite}

For $n\in\{2,\dots,9\}$ (and $n=12$ for comparison) we factor the division polynomial $\psi_n$ of $E$ over $\QQ$, form
$\mathrm{Res}_x(f(x),64T+x^3)$ for each factor $f$, factor again, and keep the factors with a real root in
$(0,\frac14]$, counted exactly by Sturm sequences (script \texttt{tors\_eta.gp}; an independent referee script
\texttt{r3\_tors.gp} repeats this for all $n\le24$; PARI's \texttt{elldivpol} includes the $2$-torsion factor for even $n$).
Since $\theta$ depends only on $x^3$, and $\theta(\eta)=\theta(1-\eta)$, this lists $\theta$ for all torsion points
of these orders and both branches $\eta,1-\eta$. For each $\theta$ we also factor
$\mathrm{Res}_T(g(T),T-X(1-X))$ to get $\eta$, and test whether the fields are abelian over $\QQ$ with
\texttt{galoisinit}, which succeeds for every Galois field with abelian group, so a failure certifies that the field
is not abelian; the referee script \texttt{r3\_tors.gp} confirms the negative cases with Frobenius cycle types. The
result is Table~\ref{tab:finite}.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llllll@{}}
\toprule
order & $\theta$ & $\QQ(\theta)$ & $\QQ(\eta)$ & $\fn$ & $\alpha(\eta)$, $\eta\le\frac12$ \\
\midrule
$2$ & $\frac14$ & $\QQ$ & $\QQ$ & $2$ & $\frac12$ \\
$5$ & $\theta_5=0.0412898214\ldots$ & cyclic, deg.\ $4$ & deg.\ $8$, not Galois & $5$ & $\frac15$ \\
$7$ & $\theta_7=0.1061286002\ldots$ & cyclic, deg.\ $6$ & deg.\ $12$, not Galois & $7$ & $\frac27$ \\
$9$ & $\theta_9=0.1506442514\ldots$ & cyclic, deg.\ $3$ & cyclic, deg.\ $3$ & $\lambda^3$ & $\frac13$ \\
\midrule
$8$ & $0.0105964560\ldots$ & deg.\ $8$, non-ab. & deg.\ $16$, non-ab. & $2^3$ & $\frac18$ \\
$12$ & $0.0757370325\ldots$ & deg.\ $4$, $D_4$ & deg.\ $4$, non-ab. & $4\lambda$ & $\frac14$ \\
\bottomrule
\end{tabular}
\caption{All torsion points of order dividing $4,5,6,7$ or $9$ with $\theta\in(0,\frac14]$ (rows 1--4; orders $3,4,6$
give nothing new), and two points outside the survivors for comparison (rows 5--6). The values of
$\alpha$ in rows 1--4 are certified in Lemma~\ref{lem:values}; those in rows 5--6 are numerical identifications
(rational by Theorem~\ref{thm:A}) and are not used. For $\eta>\frac12$ replace $\alpha$ by $1-\alpha$.}
\label{tab:finite}
\end{table}

\begin{lemma}\label{lem:values}
At the points of rows 1--4, with $\eta\le\frac12$, $\alpha(\eta)$ equals $\frac12$, $\frac15$, $\frac27$, $\frac13$
respectively.
\end{lemma}

\begin{proof}
Each $\alpha$ is rational by Theorem~\ref{thm:A}, with denominator dividing $n=2,5,7,9$ by
Lemma~\ref{lem:denominator}. Arb ball arithmetic at $400$ bits (script \texttt{certify\_values.py}) places $\alpha$
within $10^{-117}$ of the stated fractions, and two distinct fractions with denominators dividing $n$ differ by
at least $1/n^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:P}]
If $\theta$ is algebraic, so is $\eta$. If $P(\eta)$ has infinite order, $\alpha(\eta)$ is transcendental by
Theorem~\ref{thm:A}. If it is torsion, $x(P)^3=-64\theta$ lies in an abelian extension, so by
Propositions~\ref{prop:conj} and~\ref{prop:survivors} $P\in E[4]\cup E[5]\cup E[6]\cup E[7]\cup E[9]$, and $\theta$ is
in rows 1--4 of Table~\ref{tab:finite}. Lemma~\ref{lem:values} and $\alpha(1-\eta)=1-\alpha(\eta)$ give the values.
Conversely, these four $\theta$ are abelian and come from torsion points, so $\alpha$ is rational there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Pprime}]
If $\eta$ is abelian, so is $\theta$, and the previous proof applies with $y(P)=8\eta-4$ and $m=3$:
$P\in E[6]\cup E[9]$, so $\theta\in\{\frac14,\theta_9\}$. (Equivalently: $\eta_5$ and $\eta_7$ are not abelian, by
the fourth column of Table~\ref{tab:finite}; the two checks are independent.) The minimal polynomial of $\eta_9$ is
read off from the resultant, and $\QQ(\eta_9)=\QQ(\zeta_9)^+$, being cyclic cubic of discriminant $3^4$.
\end{proof}

\begin{remark}[Controls]
The square ($\eta=\frac12$, $\fn=2\cO$, $(\cO/2)^\times=\FF_4^\times=\mub_3$) passes both conditions, as it must.
The torsion point of order $12$ in row~6 is the second row of \cite[Table~1]{Kri26}; its annihilator $4\lambda$ fails
$(\mathrm{CONJ}_6)$ and its $\theta$ is not abelian, consistently. The theorem cannot be extended to all algebraic
$\theta$: by Corollary~\ref{cor:carleson}, every rational $\alpha$ occurs at an algebraic $\theta$.
\end{remark}

\section{Regular polygons and Carleson's triangle}\label{sec:polygons}

\begin{proof}[Proof of Corollary~\ref{cor:polygon}]
Let $\phi$ map the open regular $n$-gon conformally onto the unit disc with $\phi(\text{centre})=0$. Rotation by
$2\pi/n$ about the centre preserves the polygon, so $g=\phi\circ\mathrm{rot}\circ\phi^{-1}$ is an automorphism of
the disc fixing $0$, hence a rotation, and it has order exactly $n$. By Carath\'eodory's theorem $\phi$ extends to a
homeomorphism of the closures, which preserves cyclic order; so $g$ moves each image vertex to the next one, $g$ is
rotation by $\zeta_n=e^{2\pi i/n}$, and the vertices go to $e^{i\psi}\zeta_n^k$, $k=0,\dots,n-1$, in order. The
cross-ratio
\eqref{eq:cr} is invariant under rotations, so
\[
  \eta=\frac{(\zeta_n^a-\zeta_n^b)(\zeta_n^c-\zeta_n^d)}{(\zeta_n^a-\zeta_n^c)(\zeta_n^b-\zeta_n^d)}\in\QQ(\zeta_n)\cap\RR,
\]
which is abelian. Theorem~\ref{thm:Pprime} gives the dichotomy. For (1), $(n;a,b,c,d)=(6;0,1,3,4)$ gives
$\eta=\frac14$, and $(8;0,1,4,5)$ gives $\eta=\sin^2(\pi/8)$, $\theta=\frac18$; neither is in
$\{\frac14,\theta_9\}$. For (2), an exact computation in $\QQ(\zeta_{18})$ (script \texttt{tors\_eta.gp}) shows that
$\eta$ for $(18;0,1,3,5)$ is the root $0.18479\ldots$ of $x^3+3x^2-6x+1$, so $\eta=\eta_9\le\frac12$, and
$\alpha=\frac13$ by Lemma~\ref{lem:values}.
\end{proof}

\begin{remark}\label{rem:scan}
A double-precision scan of all configurations of four vertices with $4\le n\le210$ (script
\texttt{polygon\_scan210.py}) finds $\theta_9$ (to within $10^{-9}$) exactly when $18\mid n$, and never $\theta_5$ or
$\theta_7$, in agreement with Theorem~\ref{thm:Pprime}. For the twelve $n\le210$ with $9\mid n$ and $18\nmid n$, the
minimum of $|\theta-\theta_9|$ is at least $8\cdot10^{-8}$, far above rounding error. If $18\mid n$, the configuration
$(0,1,3,5)$ scaled by $n/18$ gives $\theta_9$; the $18$-gon has four dihedrally inequivalent $\theta_9$
configurations, and larger $n$ have further ones that are not scaled copies. We have not proved that $18\mid n$ is
necessary: the field argument gives only $9\mid n$. A $40$-digit scan for $n\le60$ (script
\texttt{polygon\_scan.py}) agrees.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:carleson}]
For rational $\alpha$, the point $\eta_\alpha$ exists and is unique because $\alpha(\cdot)$ is an increasing bijection
of $(0,1)$. The real point $P(\eta_\alpha)$ satisfies $b\,L(\eta_\alpha)=a\,L(1)$ for $\alpha=a/b$, so
$b(P(\eta_\alpha)-Q_0)=aQ_0$ and $P(\eta_\alpha)$ is torsion; in particular $\eta_\alpha$ and $\theta_\alpha$ are
algebraic. Theorems~\ref{thm:P} and~\ref{thm:Pprime} now give the two lists, since each exceptional $\theta$ gives
the two values $\alpha$ and $1-\alpha$.
\end{proof}

\section{The conditional irrationality exponent}\label{sec:mu}

We justify the first sentence of Remark~\ref{rem:mu}. The curve $C:w^3=s(1-s)$ is smooth, and on it
$s^{-2/3}(1-s)^{-2/3}ds=ds/w^2=3\,dw/(1-2s)$. On the affine curve $C\setminus\{w=0\}$ the form is $f\,dg$ with
$f=1/w^2$, $g=s$; on $C\setminus\{s=\frac12\}$ it is $f\,dg$ with $f=3/(1-2s)$, $g=w$. Let $0<\eta\le\frac12$ be
algebraic and split $[0,\eta]$ at an algebraic point $s_0\in(0,\min(\eta,\frac14)]$. On $[s_0,\eta]$ use the first
chart, parametrised by $s$ (here $w\ne0$). On $[0,s_0]$ use the second, parametrised by $w\in[0,w_0]$,
$w_0=(s_0(1-s_0))^{1/3}$, on which $s=(1-\sqrt{1-4w^3})/2$ is a $C^1$ function of $w$ and $s<\frac12$. Both pieces are
integrals of $f\,dg$ along $C^1$ paths on smooth affine curves over $\Qbar$, with algebraic endpoints; rescaling the
parameter to $[0,1]$ changes nothing. The same holds for $B(\frac13,\frac13)=2\int_0^{1/2}$. So $\alpha(\eta)$ lies in
the field generated by such integrals, and for $\eta>\frac12$ we use $\alpha(\eta)=1-\alpha(1-\eta)$. This field is
the field \texttt{curvePeriodField} of \cite{OAI382}, defined there as the subfield of $\CC$ generated over $\Qbar$ by
iterated integrals of forms $f\,dg$ along such paths; a single integral is an iterated integral of length one.

\appendix
\section{Computations}\label{sec:computation}

All scripts are in \texttt{anc/}, with their outputs. PARI scripts use PARI/GP 2.17.3 \cite{PARI}; Python scripts use
integer arithmetic, \texttt{python-flint} (Arb) and \texttt{mpmath}.

\begin{center}
\small
\begin{tabular}{@{}p{3.4cm}p{8.7cm}@{}}
\toprule
script & what it computes, and its status \\
\midrule
\texttt{conj\_enum2.py}, \texttt{ray\_lib.py} & Proposition~\ref{prop:survivors}: $(\mathrm{CONJ}_6)$ and
$(\mathrm{CONJ}_3)$ for all products of prime powers in a box containing the bounds of Lemma~\ref{lem:bounds};
component test and brute-force cross-check. \emph{Exact.} \\
\texttt{ray\_abelian.gp} & Proposition~\ref{prop:survivors}, independently: conjugation acts trivially on
$\mathrm{Cl}_\fn(K)$ (\texttt{bnrinit}, \texttt{bnrisprincipal}) exactly for the nine $(\mathrm{CONJ}_6)$
survivors. \emph{Exact.} \\
\texttt{tors\_eta.gp} & Table~\ref{tab:finite}: division polynomials, resultants, real roots in $(0,\frac14]$ (exact
Sturm counts, \texttt{polsturm}), Galois tests of $\QQ(\theta)$ and $\QQ(\eta)$; exact cross-ratios in
$\QQ(\zeta_n)$ for the hexagon, octagon and $18$-gon. \emph{Exact.} \\
\texttt{r3\_tors.gp}, \texttt{r3\_conj.gp} & Independent rechecks written during review: the torsion table for all
$n\le24$ with Sturm counts, and $(\mathrm{CONJ}_m)$ from \texttt{idealstar} generators. \emph{Exact.} \\
\texttt{certify\_values.py} & Lemma~\ref{lem:values}: Arb balls for $\alpha(\eta)$ at the four exceptional
$\theta$. \emph{Certified numerics.} \\
\texttt{polygon\_scan210.py},\newline\texttt{polygon\_scan.py} & Remark~\ref{rem:scan}: all four-vertex configurations,
$n\le210$ (double precision) and $n\le60$ ($40$ digits). \emph{Numerical.} \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the computations and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}